\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=27mm,top=27mm,bottom=28mm,headheight=15pt]{geometry}
\usepackage{enumitem,fancyhdr,xcolor}
\definecolor{ink}{HTML}{194F68}
\usepackage[colorlinks=true,urlcolor=ink,linkcolor=ink,citecolor=ink]{hyperref}
\hypersetup{pdfkeywords={Kneser tetration, Abel functions, Lie algebras, real analytic zero sets},pdfauthor={Etsuo Kato},pdftitle={Discrete exceptional partners at real heights of Kneser tetration}}
\numberwithin{equation}{section}
\theoremstyle{definition}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{remark}[theorem]{Remark}
\setlist{leftmargin=1.8em,itemsep=3pt,parsep=0pt}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Discrete exceptional partners at real heights\\[3pt] of Kneser tetration\par}
\vspace{8pt}
{\large Etsuo Kato}\par
4 January 2027
\end{center}
\begin{abstract}
Let $K(x,t)$ be normalized Kneser tetration, with the base $x>e^{1/e}$ and height $t>-2$. Wherever the base derivative is nonzero, the left logarithmic derivative in height defines a vector field on the base interval. For each fixed regular height $s$, the heights $t$ for which the two fields generate a finite-dimensional Lie algebra form a locally finite subset of $(-2,\infty)$ containing $s$. The count is uniformly bounded on compact height rectangles, even as either regular height approaches $-1$ or $0$. Outside a locally finite set of heights, every regular height has a neighborhood in which any two distinct regular heights generate an infinite-dimensional algebra. The large-base growth of the Kneser derivative lets us test against heights 1 and 2 to show that our analytic determinant does not vanish identically at any fixed regular height. For an arbitrary nonvanishing smooth common factor, the fields at heights 1, 2 and 3 provide such a test. The determinant has diagonal order ten outside a locally finite set of heights. At regular heights the tenth coefficient vanishes exactly when the field and its height derivative generate a finite-dimensional algebra. This happens at most once among the integers greater than or equal to 2. Whether any distinct regular heights form an exceptional pair remains open.
\end{abstract}
\begingroup\small
\noindent \textbf{2020 Mathematics Subject Classification.} Primary 17B66. Secondary 17B65.

\noindent \textbf{Keywords.} Kneser tetration, Abel functions, Lie algebras of vector fields, real analytic zero sets.

\endgroup
\section{Introduction and main theorem}\label{sec:1}
Write $\eta=e^{1/e}$, $U=(\eta,\infty)$ and $H=(-2,\infty)$. We use the normalized inverse $K(x,t)=\alpha_x^{-1}(t)$ of the Kneser Abel function of \cite{ref1}. It satisfies
\[
K(x,0)=1,\qquad K(x,t+1)=x^{K(x,t)},\qquad K(x,1)=x.
\]
By \cite[Theorem D]{ref1}, $K$ is real analytic on $U\times H$ and $K_t>0$. Put
\[
A(x,t)=K_t(x,t),\qquad B(x,t)=K_x(x,t),\qquad
X_t=\frac{A(x,t)}{B(x,t)}\partial_x .
\]
We call a height regular if $B(\cdot,t)$ is not identically zero. For regular $s,t$, a common regular interval is a nonempty connected open subinterval of $U$ on which both denominators are nonzero. Such intervals exist by analyticity. Dimensions below use real linear combinations and finite brackets, with $[f\partial_x,g\partial_x]=(fg'-gf')\partial_x$.

\begin{theorem}\label{th:1.1}
The regular heights are exactly $H_* = H\setminus\{-1,0\}$. For $s,t\in H_*$ the dimension $d(s,t)$ of the Lie algebra generated by $X_s,X_t$ is independent of the common regular interval. It belongs to $\{1,2,3,\infty\}$. The following assertions hold.

\begin{enumerate}
\item For each $s\in H_*$, the set $E_s=\{t\in H_*:d(s,t)<\infty\}$ is locally finite in $H$, i.e., it meets every compact subinterval of $H$ in finitely many points.
\item For compact $C\subset H$ and compact $J\subset H$, the numbers $\#(E_s\cap J)$ are bounded uniformly over $s\in C\cap H_*$.
\item There exists a real analytic function on $H^2$ whose zero set on $H_*^2$ is exactly the finite-dimensional locus. This locus is relatively closed, nowhere dense and of planar measure zero.
\item For each $s\in H_*$ at least one of $d(s,1),d(s,2)$ is infinite. Equivalently, $E_1\cap E_2=\varnothing$.
\item There is a locally finite set $F\subset H$ such that each $s\in H_*\setminus F$ has an open neighborhood $W\subset H_*$ with $d(r,t)=\infty$ for every two distinct $r,t\in W$. We can take $F\cap H_*$ to consist exactly of the heights where $X_s$ and $\dot X_s=\partial_t X_t|_{t=s}$ generate a finite-dimensional algebra. The set $F$ contains at most one integer greater than or equal to 2.
\end{enumerate}
\end{theorem}
The diagonal is included, with $d(s,s)=1$. Part 1 fixes one height. Part 5 allows both heights to vary in the same neighborhood. A planar null set could still contain an entire vertical line, so the essential step for part 1 is to exclude every regular vertical line.

For positive integer heights, \cite[Theorem 5]{ref2} excludes every distinct Kneser pair. Its conclusion alone does not rule out a third field generating finite-dimensional algebras separately with two integer fields. Here we compare the entire extensions of their coefficients in a single coordinate rectifying that third field. Neither test invokes the conclusion of \cite[Theorem 5]{ref2}. Proposition~\ref{th:4.2} uses the same growth bound as \cite[(24)]{ref2} and recovers the pair $(1,2)$ by taking $s=1$. Theorem~\ref{th:4.1} requires no growth bound.

\begin{remark}[Exponential convexity]\label{th:1.2}
Seo \cite[Theorem A]{ref4} characterizes real tetration by exponential convexity of its height derivative. For every $b>\eta$, the initial region $R^*$ in \cite[Section 3]{ref4} is precisely the chord-and-arc region of \cite[(1.2)]{ref1}. By \cite[Lemma 3.1(c) and Remark 3.2(ii)]{ref4}, the lifted Abel coordinate is injective there, extends through both open edges and has increment one. By \cite[Theorem A]{ref1} it differs from the coordinate in \cite{ref1} only by a constant. This relation extends along the real line by the Abel equation. The normalization $\kappa_b(0)=1$ in \cite[Lemma 3.3]{ref4} fixes the translation, so $\kappa_b(t)=K(b,t)$ on the real height interval. This comparison is for context. Neither exponential convexity nor the higher-rank construction of \cite{ref5} enters the proofs below.
\end{remark}

Section~\ref{sec:2} proves regularity and interval independence. Section~\ref{sec:3} gives the dimension bound and the analytic tools for the three-height test in Section~\ref{sec:4}. Section~\ref{sec:4} also proves part 4 using the Kneser growth estimates. Section~\ref{sec:5} proves parts 1–3 and the neighborhood assertion of part 5. Section~\ref{sec:5.1} relates the tenth diagonal coefficient to the height derivative. Section~\ref{sec:5.2} proves that it cannot vanish at two distinct integers greater than or equal to 2 and completes part 5.

\section{Which heights are regular?}\label{sec:2}
The identity $K(x,-1)=0$ follows from $x^{K(x,-1)}=1$. Thus $-1,0$ are singular. Write $L=\log x$. By \cite[Theorem E]{ref1}, the identity following (1.7) gives $k_x=xL/K_t(x,1)$, which tends to zero by the lower bound in (1.7). Since the scale parameter in that theorem is asymptotic to $\log L$, equation (1.8) there gives
\[
 \alpha_x(y)=k_x\log y+O(k_x|\log y|/\log L)\longrightarrow0
 \qquad(x\to\infty)
\]
locally uniformly on $(0,\infty)$. We use the full range of (1.8), including $0<y<1$. In particular no fixed height $t\ne0$ can have $K(x,t)$ equal to a fixed positive constant for all bases. This covers $t>-1$ except zero, by strict monotonicity in $t$. If $-2<t<-1$ and $K(x,t)$ were constant, its value $c$ would be negative. Then $K(x,t+2)=x^{x^c}\to1$. Local uniformity would give $t+2=\alpha_x(x^{x^c})\to0$, a contradiction. This proves the regularity assertion.

A bracket word in the two fields has a meromorphic coefficient on $U$ in the real analytic sense. Any constant linear relation among finitely many words on one common regular interval extends after multiplication by a product of powers of the two denominators. The analytic identity theorem gives the same relation on every other common regular interval. This proves the independence of the dimension, including infinite dimension.

\section{Finite-dimensional pairs in a rectifying coordinate}\label{sec:3}
The classification in a fixed coordinate containing the translation field is classical \cite[Theorem 2 and the discussion preceding Theorem 3]{ref3}. The vanishing-order argument below also appears in \cite[Appendix A]{ref2}. We include it to record precisely the entire extensions and growth bounds available in the same coordinate for several different algebras.

\begin{lemma}\label{th:3.1}
Let a finite-dimensional Lie algebra of smooth vector fields on a nonempty open interval contain $\partial_u$. Its dimension is at most three. All coefficients $h$ satisfy
\[
h'''=c h'
\]
for a common real constant $c$ (arbitrary for constants alone). Consequently each coefficient extends in $u$ to an entire function which is either a polynomial of degree at most two or a linear combination of $1,e^{\lambda u},e^{-\lambda u}$ for $\lambda$ with $\lambda^2=c\ne0$. In particular, the nonzero frequencies are real or purely imaginary, and each extension has a bound $Ce^{C|z|}$ for some $C>0$.
\end{lemma}

\begin{proof} The coefficient space $V$ is closed under $D=d/du$ and contains $1$. The characteristic polynomial of $D$ on $V$ annihilates every element, so the coefficients solve a common monic constant-coefficient linear differential equation and are real analytic even under the smooth hypothesis. At an interior point the maximum order of vanishing among nonzero functions of $V$ is finite, by finite dimensionality and analyticity. If it is $m\ge3$, take a function $h$ of order $m$. The coefficient $hh''-(h')^2$ of the bracket with its derivative has order $2m-2>m$ and nonzero leading coefficient. Thus the two-jet map is injective.

In dimension three choose a basis of orders $0,1,2$ with first coefficient $1$. Pairwise brackets have orders $0,1,2$, respectively, so the algebra is perfect. Every adjoint has trace zero since it is a sum of commutators of endomorphisms. In particular $D=\operatorname{ad}_{\partial_u}$ on coefficients has trace zero and kills $1$. Its characteristic polynomial is $z^3-cz$, and Cayley–Hamilton gives the equation. In dimension two, $V=\langle1,h\rangle$ with $h'=a+bh$, hence $h'''=b^2h'$. The remaining case consists of constants. Solving the equation gives the asserted extensions.
\end{proof}

\begin{lemma}\label{th:3.2}
If $\ell$ and $e^{-\ell}$ on a nonempty real open interval are each quotients of entire functions bounded by $C e^{C|z|}$, with a common $C>0$ for all four functions, then $\ell$ is affine there. The denominators are assumed nonzero on the interval.
\end{lemma}

\begin{proof} The meromorphic extension of $\ell$ has no pole. Indeed, away from the poles the exponential agrees by continuation with the second quotient, and a pole of $\ell$ would give an essential singularity of the exponential. Therefore $\ell$ extends to an entire function. Write $e^{-\ell}=P/Q$, translating the origin inside the interval so that $P(0)Q(0)\ne0$.

On a circle of radius $R$, let $M_R$ denote normalized angular average. The growth bound gives $M_R\log^+|P|=O(1+R)$, while the subharmonic mean inequality gives $M_R\log|P|\ge\log|P(0)|$. Thus $M_R\bigl|\log|P|\bigr|=O(1+R)$, and similarly for $Q$. We may take radii avoiding their zeros. It follows that $M_R|\operatorname{Re} \ell|=O(1+R)$. For $k\ge1$, the $k$th Fourier coefficient of $\operatorname{Re} \ell(Re^{i\theta})$ equals half the $k$th Taylor coefficient of $\ell$ times $R^k$. Letting $R$ tend to infinity kills every coefficient with $k\ge2$.
\end{proof}

\section{Tests at integer heights}\label{sec:4}
As in \cite[Section 10.2]{ref2}, the recurrence gives, with $L=\log x$ and $v=K_t(x,1)$,
\begin{equation}\label{eq:4.1}
 X_1=v\partial_x,\qquad
 X_2=v\frac{L}{1+L}\partial_x,\qquad
 X_3=v\frac{L^2}{L^2+L+e^{-L}}\partial_x . 
\end{equation}
Indeed $K_x(x,1)=1$, and if $T_n(x)=K(x,n)$, the next height has base derivative $T_{n+1}(LT_n'+T_n/x)$ and height derivative $LT_{n+1}K_t(x,n)$. This also proves regularity throughout $U$ at positive integers.

\begin{theorem}\label{th:4.1}
On any nonempty open interval in $(1,\infty)$ let the three fields be given by \eqref{eq:4.1} with an arbitrary nowhere-zero smooth $v$. For every nowhere-zero smooth field $Y$, at least one algebra $\operatorname{Lie}(Y,X_j)$, $1\le j\le3$, is infinite-dimensional.
\end{theorem}

\begin{proof} Rectify $Y$ to $\partial_u$ and write $X_j=h_j(u)\partial_u$. Suppose that each of the three algebras is finite-dimensional. Lemma~\ref{th:3.1} applies separately, with potentially different constants. Smooth rectification suffices because the lemma gives analytic coefficients in that coordinate. The functions $h_j$ have entire extensions of at most exponential type. Ratios are unchanged in the new coordinate. Since $L>0$, none of the three coefficients vanishes. From \eqref{eq:4.1} we recover
\begin{equation}\label{eq:4.2}
 L=\frac{h_2}{h_1-h_2},\qquad
 e^{-L}=\frac{h_1h_2(h_2-h_3)}{(h_1-h_2)^2h_3}. 
\end{equation}
Here $h_1-h_2=h_1/(1+L)\ne0$. Products and sums preserve the exponential bound in Lemma~\ref{th:3.2}. Hence $L=au+b$ with $a\ne0$, as $x$ is a local coordinate.

Now $(1+L)h_2=Lh_1$. In each $h_j$ any nonzero frequency has a constant coefficient by Lemma~\ref{th:3.1}. For a frequency $\lambda\ne0$ in this identity we must have $(1+L)c_2=Lc_1$ for constants $c_1,c_2$, allowing zero for an absent frequency. Thus $c_1=c_2=0$. Here we use independence of distinct exponential frequencies over polynomials. To isolate one term, apply to the identity the product of $(D-\mu)^{1+\deg p_\mu}$ over all other frequencies with nonzero polynomial coefficient $p_\mu$. These operators annihilate the other terms and act injectively on the polynomial factor of the chosen frequency. We conclude that $h_1,h_2$ are polynomials.

Finally
\begin{equation}\label{eq:4.3}
 (L^2+L+e^{-L})h_3=L^2h_1. 
\end{equation}
Write $h_3$ as a finite exponential polynomial, with real parts of frequencies ordered after changing the sign of $u$ if needed so that $a>0$. A frequency of strictly positive maximal real part cannot cancel in $(L^2+L)h_3$, because the exponential factor shifts all real parts down by $a$. Thus every frequency has real part at most zero. A frequency of minimal real part now gives a strictly negative real part after the shift, absent from both $(L^2+L)h_3$ and the polynomial on the right. This contradicts $h_3\ne0$.
\end{proof}

\noindent \textbf{Sharpness for arbitrary factors.} Take $v=x(1+\log x)$ and $Y=x\partial_x$. In the coordinate $u=\log x$ the coefficients of $Y,X_1,X_2$ are $1,1+u,u$, respectively. Both separate algebras have dimension two. More generally, for any prescribed two positive integer heights $i<j$, \cite[Theorem 3]{ref2} realizes a finite pair with positive factor. Taking $Y=X_i$ defeats both tests. Thus for the fields $X_n$ generated from $v$ by the recurrence above, no two positive integer heights work uniformly over all such factors.

\begin{proposition}[Kneser factor]\label{th:4.2}
For $s\in H_*$, the two algebras generated by $X_s$ separately with $X_1$ and $X_2$ cannot both be finite-dimensional.
\end{proposition}

\begin{proof} We use \cite[Theorem E, (1.7)]{ref1} in the form
\begin{equation}\label{eq:4.4}
 L\log L\ \lesssim\ v(x)/x\ \lesssim\ L(\log L)^3
 \qquad (x\to\infty), 
\end{equation}
where the implicit constants are positive and independent of $x$. In particular $v/x$ cannot be asymptotic to $CL^r$ for any real $r$ and $C>0$. The lower bound excludes $r\le1$ and the upper bound excludes $r>1$.

Suppose both algebras are finite-dimensional. Fix $x_*\in U$ and set
\[
 u(x)=\int_{x_*}^x\frac{B(y,s)}{A(y,s)}\,dy .
\]
This is real analytic on all of $U$ because $A>0$. On a regular interval it rectifies $X_s$. Write $X_j=h_j(u)\partial_u$ for $j=1,2$ there. Lemma~\ref{th:3.1} gives entire functions $h_j$, possibly with different frequencies. The identities
\[
 h_1(u(x))=v(x)u'(x),\qquad
 h_2(u(x))=L\big(h_1(u(x))-h_2(u(x))\big)
\]
extend throughout $U$. The meromorphic function $\mathcal R=h_2/(h_1-h_2)$ satisfies $\mathcal R(u(x))=L$ wherever the denominator is nonzero. The denominator along $u(x)$ is analytic and nonzero on the initial interval since it equals $h_1(u(x))/(1+L)$ there. Its zeros are therefore isolated. A pole at an attained value would contradict local boundedness of $L$ along the punctured interval. After removable singularities are filled in,
\begin{equation}\label{eq:4.5}
 \mathcal R'(u(x))u'(x)=1/x,\qquad
 v(x)/x=h_1(u(x))\mathcal R'(u(x)). 
\end{equation}
Thus $u'$ never vanishes, so $h_1(u(x))=v(x)u'(x)\ne0$ and $h_1-h_2=h_1/(1+L)\ne0$ along the entire image. As $x\to\infty$, $u$ tends monotonically to an endpoint $u_0$ and $\mathcal R(u)\to+\infty$.

If $u_0$ is finite, $\mathcal R$ has a pole of order $m\ge1$ there. With $j\ge0$ the vanishing order of $h_1$ there, put $\rho=|u-u_0|$. The leading Laurent terms give $L\sim c_1\rho^{-m}$, $|\mathcal R'|\sim mc_1\rho^{-m-1}$ and $|h_1|\sim c_2\rho^j$ with $c_1,c_2>0$. Eliminating $\rho$ in \eqref{eq:4.5} gives $v/x\sim CL^{1+(1-j)/m}$, contradicting \eqref{eq:4.4}.

Otherwise reverse the coordinate if necessary, replacing $h_j(u)$ by $-h_j(-u)$ in the new coordinate, so $u\to+\infty$. We have $h_2/h_1=L/(1+L)\to1$. By Lemma~\ref{th:3.1} each real coefficient is a polynomial, a sum $a e^{\lambda u}+b+c e^{-\lambda u}$ with $\lambda>0$, or a trigonometric polynomial. The ratio limit holds on a full half-line because $u$ is continuous, monotone and unbounded in this direction. The only unbounded forms are a nonconstant polynomial and a real exponential sum with a growing term. They cannot have ratio tending to one with each other.

\begin{itemize}
\item If either coefficient is bounded as $u\to+\infty$, both are bounded and $h_1-h_2\to0$. Their constant and oscillatory parts must agree. Indeed, averaging the difference against each conjugate frequency on a growing interval gives zero in the limit, and decaying exponentials make no contribution. A nonconstant oscillatory part would force both functions to be identical, since neither could then contain a decaying term. This contradicts $h_1-h_2\ne0$. Thus both tend to a common constant $b$. If $b=0$, the two pure decaying exponentials must coincide by the ratio limit, again impossible. Otherwise the nonzero difference is a sum of at most two decaying exponentials. Retaining its slowest surviving term gives $h_1-h_2\sim d_0 e^{-\mu u}$ with $d_0\ne0$, $\mu>0$. The logarithmic derivative of this difference tends to $-\mu$, while $h_2'/h_2\to0$. Hence $\mathcal R'/\mathcal R\to\mu$ and $v/x\sim b\mu L$.
\item If one is an unbounded polynomial, both are polynomials of the same degree $d$ by the ratio limit. The rational function $\mathcal R$ has leading term $\kappa u^k$ at infinity with $k\ge1$. Its derivative has leading term $k\kappa u^{k-1}$, so $v/x\sim CL^{1+(d-1)/k}$.
\item In the remaining case both have the same growing term $a e^{\lambda u}$ by the ratio limit. In $w=e^{\lambda u}$ the quotient $\mathcal R$ is rational with leading term $\kappa w^k$, $k\ge1$. Since $d/du=\lambda w\,d/dw$, we obtain $\mathcal R'/\mathcal R\to k\lambda$ and $v/x\sim CL^{1+1/k}$.
\end{itemize}
All constants in these leading equivalents are nonzero. Each case contradicts \eqref{eq:4.4}, proving the proposition.
\end{proof}

By interval independence we may run both tests on the same regular interval, since the integer fields are regular throughout $U$. Symmetry of $d$ then gives $E_1\cap E_2=\varnothing$, as asserted in Theorem~\ref{th:1.1}(4).

\noindent \textbf{Comparison with Seo's rank-four function.} Fix $b>\eta$ and let $\ell$ be the fixed point of the principal logarithm to base $b$ in the upper half-plane $\mathbb H$. By \cite[Theorem 3.1]{ref5} applied to $P(w)=b^w$ on $X=\mathbb H$, the Abel coordinate $\mathcal A$ is univalent on the plane cut along the two rays $\{x\pm i\operatorname{Im}\ell:x\le\operatorname{Re}\ell\}$. This domain contains the region of \cite[(1.2)]{ref1} and neighborhoods of both open edges. The identity $\mathcal A(b^z)=\mathcal A(z)+1$ holds for real $z$ and extends along the open chord by the identity theorem, since its image is the open circular edge. By \cite[Theorem A]{ref1} the coordinates differ only by a constant there. Continuation along the real axis and $\mathcal A(1)=\alpha_b(1)=0$ give $H_4(t)=K(b,t)$, where $H_4$ denotes the real inverse of $\mathcal A$ with this normalization, as in \cite[Section 7]{ref5} for large $b$.

For large $b$ put $B_*=\log b$ and $P_*=1/\mathcal A'(0)$. By \cite[Lemma 7.1]{ref5}, $(\log B_*)/(8B_*)\le P_*\le B_*/2$. Differentiation at heights $-1$ and $0$ gives $H_4'(0)=B_*P_*$ and $H_4'(1)=bB_*^2P_*$. The resulting lower bound has the same order as in \eqref{eq:4.4}, but the upper bound $bB_*^3/2$ is larger. Both bounds used in our proofs come from \cite{ref1}.

\section{An exact analytic test on the height plane}\label{sec:5}
We use the quadratic first integral of \cite[Proposition 5.1]{ref2} to obtain a single determinant involving only first base derivatives of $A,B$. The analytic argument below allows constant ratios and isolated zeros of $Xf$. Only the first field needs to be nonvanishing.

\begin{proposition}\label{th:5.1}
For a nowhere-zero real analytic field $X$ and a real analytic function $f$ on a nonempty open interval, put $Y=fX$. Then the generated algebra is finite-dimensional exactly when
\[
 (Xf)^2,\quad 1,\quad f,\quad f^2
\]
are linearly dependent over $\mathbb R$.
\end{proposition}

\begin{proof} A constant ratio gives dimension one and dependence. Otherwise $1,f,f^2$ are independent. Rectify $X$ to $\partial_u$ and use primes temporarily for $u$-derivatives. In finite dimension Lemma~\ref{th:3.1} gives $f'''=cf'$, hence $f''=cf+a$ and $(f')^2=cf^2+2af+b$. Conversely, dependence gives the last identity for some real $a,b,c$. Differentiation gives $f''=cf+a$ wherever $f'\ne0$, hence everywhere by analyticity. The span of $1,f,f'$ is closed under the coefficient bracket since $ff''-(f')^2=-af-b$.
\end{proof}

Now write $A_s=A(x,s)$, $B_s=B(x,s)$ and similarly for $t$. For $X=X_s$, $Y=X_t$ we have $f=N/M$ with $N=A_tB_s$, $M=A_sB_t$. With primes now denoting base derivatives, multiply the four functions by $A_s^2B_s^2B_t^4$ to obtain
\begin{equation}\label{eq:5.1}
 (q_1,q_2,q_3,q_4)=
 \big((N'M-NM')^2,\ A_s^2B_s^2B_t^4,\
 A_sA_tB_s^3B_t^3,\ A_t^2B_s^4B_t^2\big). 
\end{equation}
All four extend analytically to $U\times H^2$.

Choose once and for all a compact interval $J_0\subset U$ of positive length. Set
\begin{equation}\label{eq:5.2}
 G_{ij}(s,t)=\int_{J_0}q_i(x,s,t)q_j(x,s,t)\,dx,\qquad
 \Delta(s,t)=\det G(s,t). 
\end{equation}
The entries are real analytic on $H^2$. Around each parameter pair use local holomorphic extensions on a finite cover of $J_0$ and shrink to a common parameter polydisc. Integrating on finitely many subintervals gives holomorphic dependence there. The Gram matrix is positive semidefinite, and $\Delta=0$ precisely when a nontrivial linear combination of the four functions has zero squared integral, hence vanishes throughout $J_0$ by continuity. For regular heights the common factor is nonzero on a subinterval of $J_0$. Analytic continuation and Proposition~\ref{th:5.1} give
\begin{equation}\label{eq:5.3}
 d(s,t)<\infty\quad\Longleftrightarrow\quad\Delta(s,t)=0
 \qquad(s,t\in H_*). 
\end{equation}
Interchanging $s,t$ exchanges $N,M$ and hence exchanges $q_2,q_4$ while fixing $q_1,q_3$. Simultaneous row and column permutation therefore gives $\Delta(s,t)=\Delta(t,s)$ on all of $H^2$. At either singular height $\sigma$, both $B_\sigma$ and its base derivative vanish identically. Thus all four functions vanish if $s=\sigma$ or $t=\sigma$. These lines are excluded from \eqref{eq:5.3}.

\begin{proof}[Proof of Theorem~\ref{th:1.1}, parts 1–3 and the neighborhood assertion of part 5]

\noindent \textbf{Parts 1 and 3.} By Section~\ref{sec:2} and Lemma~\ref{th:3.1} the dimension is well defined and can only be $1,2,3$ or infinity. Fix $s\in H_*$. Proposition~\ref{th:4.2} makes at least one of $\Delta(s,1),\Delta(s,2)$ positive. Alternatively, Theorem~\ref{th:4.1} with $Y=X_s$ gives a positive value among the first three tests without \eqref{eq:4.4}. Thus $\Delta(s,\cdot)$ has isolated zeros throughout $H$, even at singular partner heights. This proves part 1. By \eqref{eq:5.3} the locus is relatively closed with empty interior, and its countable fibers give measure zero by Fubini. This proves part 3.

\noindent \textbf{Part 2.} We must first remove identically zero singular fibers. For each $\sigma\in\{-1,0\}$ let $m_\sigma$ be the least $m$ for which $\partial_s^m\Delta(\sigma,\cdot)$ is not identically zero. Such an order exists, since otherwise analyticity in $s$ for each fixed $t$ would force $\Delta\equiv0$. The quotient
\[
 \widetilde\Delta(s,t)=\frac{\Delta(s,t)}{(s+1)^{m_{-1}}s^{m_0}}
\]
extends real analytically across both lines by the local Taylor expansions in $s-\sigma$. On each line its restriction is a nonzero constant multiple of the corresponding first nontrivial derivative. Hence no fiber $\widetilde\Delta(s,\cdot)$ is identically zero, and for regular $s$ the zeros are unchanged. At every point of $C\times J$ some $\partial_t^k \widetilde\Delta$ is nonzero, allowing $k=0$. On a small open rectangle this derivative stays nonzero. Each vertical interval there contains at most $k$ distinct zeros by Rolle's theorem. Summing these bounds over a finite subcover proves the required uniform estimate.

\noindent \textbf{Part 5, neighborhood assertion.} We have $\widetilde\Delta(s,s)=0$ first for regular $s$ and then throughout $H$ by continuity. Let $n\ge1$ be least such that $g(s)=(\partial_t^n \widetilde\Delta)(s,s)$ is not identically zero. To see that such an order exists, fix any $s_0\in H$. The nonzero analytic fiber at $s_0$ has a zero of finite order at $t=s_0$, so some diagonal derivative is nonzero there. By minimality, all lower derivatives vanish along the entire diagonal. Expanding in $t-s$ gives
\[
 \widetilde\Delta(s,t)=(t-s)^n S(s,t),\qquad S(s,s)=g(s)/n!,
\]
with $S$ real analytic on $H^2$. The zero set $F$ of $g$ is locally finite in $H$. For regular $s\notin F$, continuity gives a neighborhood $W\subset H_*$ of $s$ with $S$ nonzero on $W\times W$. Equation \eqref{eq:5.3} proves the neighborhood assertion. We identify the regular members of $F$ below.
\end{proof}

\subsection{The diagonal coefficient and the height derivative}\label{sec:5.1}
The neighborhood assertion does not require the value of $n$. To identify $F$ we first compute the coefficient of order ten.

\begin{proposition}\label{th:5.2}
There is a real analytic function $\Psi$ on $H^2$ such that
\begin{equation}\label{eq:5.4}
 \Delta(s,t)=(t-s)^{10}\Psi(s,t),\qquad \Gamma(s):=\Psi(s,s)\ge0. 
\end{equation}
For $s\in H_*$, write $\dot X_s=\partial_t X_t|_{t=s}$ on any nonempty open interval where $B(\cdot,s)$ is nowhere zero. Then
\begin{equation}\label{eq:5.5}
 \Gamma(s)=0\quad\Longleftrightarrow\quad
 \dim_{\mathbb R}\operatorname{Lie}(X_s,\dot X_s)<\infty . 
\end{equation}
\end{proposition}

\begin{proof} Put $\varepsilon=t-s$, $\omega=B_s^2B_t^2$ and $Z=(N-M)/(t-s)$, with the notation of \eqref{eq:5.1}. The numerator vanishes at $t=s$, so $Z$ extends analytically, including at singular heights. Replace the four functions by
\[
 (q_1,q_2,q_3-q_2,q_4-2q_3+q_2).
\]
This triangular change has determinant one and preserves the Gram determinant. Using $N=M+\varepsilon Z$ and differentiating only in the base gives the exact tuple
\[
 \big(\varepsilon^2(Z'M-ZM')^2,\ \omega M^2,\
       \varepsilon \omega MZ,\ \varepsilon^2 \omega Z^2\big).
\]
Define $\Psi$ as the Gram determinant on $J_0$ of the four coefficients after extracting the displayed powers of $\varepsilon$. These coefficients are analytic without any division by $B_s$ or $B_t$. Factoring from the rows and columns gives the exponent $2(2+0+1+2)=10$ in \eqref{eq:5.4}.

At $t=s$ we have $M=A_sB_s$ and $Z=\dot A_s B_s-A_s\dot B_s$, where dots indicate height derivatives. On a regular interval set
\[
 \varphi_s=\frac{\dot A_s}{A_s}-\frac{\dot B_s}{B_s}
           =\left.\frac ZM\right|_{t=s},\qquad
 \dot X_s=\varphi_s X_s .
\]
The tuple defining $\Gamma$ there is
\[
 A_s^2 B_s^6\big((X_s\varphi_s)^2,\ 1,\ \varphi_s,\ \varphi_s^2\big).
\]
Indeed $X_s\varphi_s=(A_s/B_s)(Z'M-ZM')/M^2$ on the diagonal. The preceding analytic tuple defines these products across all denominator zeros. A regular subinterval exists inside $J_0$, and a linear relation there extends across $U$ for the cleared functions. Applying Proposition~\ref{th:5.1} proves \eqref{eq:5.5}, including $\dot X_s\equiv0$.
\end{proof}

By \eqref{eq:5.5}, the zero set of $\Gamma$ on $H_*$ is independent of $J_0$, though the values may depend on it. Equation \eqref{eq:5.4} gives $n\ge10$ since all lower diagonal derivatives of $\widetilde\Delta$ vanish first at regular heights and then on $H$ by continuity. At regular $s$ the coefficient of $(t-s)^{10}$ in $\widetilde\Delta$ is
\[
 \frac{\Gamma(s)}{(s+1)^{m_{-1}}s^{m_0}} .
\]

\subsection{Nonvanishing at integer heights}\label{sec:5.2}
\begin{theorem}\label{th:5.3}
For normalized Kneser tetration and any integers $2\le i<j$,
\begin{equation}\label{eq:5.6}
 \Gamma(i)+\Gamma(j)>0. 
\end{equation}
In particular $\Gamma\not\equiv0$ and $n=10$.
\end{theorem}

\begin{proof} Fix $i,j$ and suppose that both values vanish. We will compare the two coefficients in coordinates whose difference tends to zero. The recurrence controls all intermediate heights without any assumption on their Lie algebras.

\noindent \textbf{Integer increments.} Put $L=\log x$, $p=v/x$, $r(x,t)=B(x,t)/A(x,t)$ and $r_k=r(x,k)$. For positive integers $k$ write $T_k=K(x,k)$, $A_k=K_t(x,k)$ and $a_k=K_{tt}(x,k)/A_k$. As before, dots denote height derivatives, primes base derivatives, and $\varphi_k=-\dot r_k/r_k$. All $r_k$ are positive by the recurrence in Section~\ref{sec:4}. Differentiating the functional equation gives
\begin{equation}\label{eq:5.7}
 \begin{aligned}
 r(x,t+1)-r(x,t)&=\frac{K(x,t)}{xL A(x,t)},\\
 r(x,t+2)-r(x,t+1)&=\frac{1}{xL^2 A(x,t)}.
 \end{aligned} 
\end{equation}

The first identity is equivalent to \cite[Lemma 7.2, (8)]{ref6}, as explained in Remark~\ref{th:5.4}.

At the first two positive heights, $r_1=1/v$, $r_2=(1+1/L)/v$. Define
\begin{equation}\label{eq:5.8}
 e_k=r_{k+2}-r_{k+1}=\frac{1}{xL^2 A_k},\quad
 \theta_k=\frac{r_{k+1}}{r_{k+2}},\quad
 D_k=a_k-\varphi_{k+1}. 
\end{equation}
Height differentiation of the second line of \eqref{eq:5.7} gives $\dot r_{k+2}-\dot r_{k+1}=-a_ke_k$. Using $A_{k+1}=LT_{k+1}A_k$ and $a_{k+1}=a_k+LA_k$, we obtain
\begin{equation}\label{eq:5.9}
 \varphi_{k+2}-\varphi_{k+1}=(1-\theta_k)D_k,\qquad
 D_{k+1}=\theta_kD_k+LA_k. 
\end{equation}
To initialize this recurrence, differentiate the first line of \eqref{eq:5.7} in height at $t=1$. Since $B_1=1$ and $\dot B_1=v'$, we have
\[
 \dot r_2-\dot r_1=\frac1{xL}-\frac{a_1}{Lv},\qquad
 \varphi_1=a_1-v'.
\]
Substitution gives $(L+1)\varphi_2=L\varphi_1+a_1-p$, hence
\begin{equation}\label{eq:5.10}
 D_1=p+\frac{L}{L+1}xp'(x). 
\end{equation}
For example $1-\theta_1=1/[x(L^2+L)+1]$, so
\begin{equation}\label{eq:5.11}
 [x(L^2+L)+1](\varphi_3-\varphi_2)=p+\frac{L}{L+1}xp'(x). 
\end{equation}

\noindent \textbf{Coordinates at infinity.} Below $x$ is sufficiently large, $q=\log L$, and constants may depend on the fixed pair. In particular $C>0$ may increase from line to line. By \eqref{eq:4.4}, $Lq\lesssim p\lesssim Lq^3$. For $1\le k\le j$, $A_k\ge v$ since $L>1$ and $T_k\ge x$. Summing \eqref{eq:5.8} from $r_2$ gives $1/v\le r_k\lesssim 1/v$ and thus
\[
 \frac1{xLq^3}\lesssim r_k\lesssim\frac1{xLq}.
\]
Write $E=r_j-r_i=\sum_{k=i-1}^{j-2}e_k>0$. Choose primitives $u_i'=r_i$, $u_j'=r_j$ with
\begin{equation}\label{eq:5.12}
 u_i(x)-u_j(x)=I(x):=\int_x^\infty E(y)\,dy
 \lesssim\frac{1}{xL^3q},\qquad I(x)\lesssim xq^2 E(x). 
\end{equation}
Indeed $E\lesssim1/(xL^2v)$ gives the first bound. For the second, $A_k/v=L^{k-1}\prod_{\ell=2}^k T_\ell$ is nondecreasing, with the empty product equal to one. For $y\ge x$ the bounds on $p$ give $v(x)/v(y)\lesssim(x/y)q^2$, using $\log y\ge L$ and $\log\log y\ge q$. Hence $e_k(y)/e_k(x)\lesssim (x/y)^2q^2$. All summands are positive, so the same bound holds for $E(y)/E(x)$. Integrating and using $\int_x^\infty (x/y)^2\,dy=x$ yields the second estimate in \eqref{eq:5.12}. No monotonicity of $v$ is assumed.

For $\mu=i,j$, the coordinate $u_\mu$ rectifies $X_\mu$ and the coefficient of $\dot X_\mu$ is $\varphi_\mu$. By \eqref{eq:5.5} and Lemma~\ref{th:3.1}, $\varphi_\mu(x)=h_\mu(u_\mu(x))$ for an entire exponential polynomial $h_\mu$. The additive constants in \eqref{eq:5.12} merely translate the arguments. Since $dq=dx/(xL)$, both coordinates are $O(1+\log q)$. Consequently $|h_\mu(z)|+|h_\mu'(z)|=O(q^C)$ throughout any real range $|z|\le C_0(1+\log q)$ with fixed $C_0$.

\noindent \textbf{Agreement in the aligned coordinates.} Put $\delta=h_j-h_i$. We first show that for every $\nu>0$,
\begin{equation}\label{eq:5.13}
 \delta(u_i(x))=O(q^{-\nu}). 
\end{equation}
For each large $x$, choose $y\in(x,2x)$ by the mean value theorem so that $|yp'(y)|\le2|p(2x)-p(x)|=O(Lq^3)$. Thus $|D_1(y)|=O(Lq^3)$ by \eqref{eq:5.10}. All estimates at $y$ below use the comparability of $\log y$ with $L$ and of $\log\log y$ with $q$.

At a common base, $0<\theta_k<1$ and \eqref{eq:5.9} give
\[
 |D_k|\le |D_1|+L\sum_{\ell<k,\ \ell\ge1}A_\ell,\qquad
 1-\theta_k=\frac{e_k}{r_{k+2}}\le\frac{p}{L^2 A_k}.
\]
At $y$ the contribution of $|D_1|$ to $(1-\theta_k)|D_k|$ is $O(q^3/(xL))$ since $A_k\ge v$. For $k\ge2$ the remaining contribution is bounded by a constant times
\[
 \frac{p A_{k-1}}{L A_k}=\frac{p}{L^2 T_k}\lesssim\frac{q^3}{xL},
\]
using $A_\ell\le A_{k-1}$ for $\ell<k$. Summing \eqref{eq:5.9} therefore gives $|\varphi_j(y)-\varphi_i(y)|=O(q^3/(xL))$. Each coordinate varies by $O(1/(Lq))$ on $[x,2x]$. By \eqref{eq:5.12}, both arguments at $y$ are within $O(1/(Lq))$ of $u_i(x)$. Applying the derivative bound on the intervening segments gives
\[
 |\delta(u_i(x))|=O\left(\frac{q^3}{xL}+\frac{q^C}{Lq}\right).
\]
Since $L=e^q$, this proves \eqref{eq:5.13} for every sufficiently large $x$, although $y$ was selected separately for each $x$.

\noindent \textbf{Rigidity.} If $u_i$ increases to a finite endpoint $b$, then $b-u_i(x)\gtrsim\int_q^\infty z^{-3}\,dz=1/(2q^2)$. A nonzero $\delta$ has some finite vanishing order $m\ge0$ at $b$, giving $|\delta(u_i(x))|\gtrsim q^{-2m}$ in contradiction to \eqref{eq:5.13}.

If $u_i\to+\infty$, its image contains a half-line. Since $u_i=O(1+\log q)$, \eqref{eq:5.13} implies $\delta(u)=O(e^{-\kappa u})$ there for every $\kappa>0$. A nonzero exponential polynomial cannot decay this fast. Among its terms $P_\lambda(u)e^{\lambda u}$ with distinct frequencies, take the largest real part $\rho$ and then the largest degree $d$ at that real part. Division by $e^{\rho u}u^d$ leaves a nonzero trigonometric polynomial plus $o(1)$. Its mean square tends to the sum of the squared moduli of its coefficients, precluding convergence to zero. Thus $h_i=h_j$ in either case.

\noindent \textbf{Comparison of the two bounds.} Write $h=h_i=h_j$. Applying the mean value theorem to $h$ between $u_i(x)$ and $u_j(x)$ and using \eqref{eq:5.12} gives, for every sufficiently large $x$,
\begin{equation}\label{eq:5.14}
 |\varphi_j-\varphi_i|\lesssim q^C I(x)\lesssim xq^{C+2} E(x). 
\end{equation}
There are arbitrarily large $x$ with $p'(x)\ge0$, since otherwise $p$ would eventually decrease despite tending to infinity. These bases need not be the points $y$ used to prove \eqref{eq:5.13}. Differentiating the first line of \eqref{eq:5.7} in height and using $\dot B_k=A_k'$ gives
\[
 r_{k+1}D_k=r_{k+1}a_k+\dot r_{k+1}
 =\frac{A_k'}{A_k}+\frac1{xL}=\frac{d}{dx}\log(LA_k).
\]
At these bases $v'/v=1/x+p'/p\ge1/x$. Since $A_k/v$ is nondecreasing, $A_k'/A_k\ge v'/v$. Hence $r_{k+1}D_k\ge 1/(xL)+1/x=r_2p$. Now \eqref{eq:5.9} reads
\[
 \varphi_{k+2}-\varphi_{k+1}
 =r_{k+1}D_k\left(\frac1{r_{k+1}}-\frac1{r_{k+2}}\right).
\]
The parenthesis is strictly positive by \eqref{eq:5.8}. Summing at the same base gives
\begin{equation}\label{eq:5.15}
 \begin{aligned}
 \varphi_j-\varphi_i
 &\ge r_2p\sum_{k=i-1}^{j-2}\left(\frac1{r_{k+1}}-\frac1{r_{k+2}}\right)\\
 &=\frac{r_2p}{r_i r_j}E(x)\gtrsim pv E(x).
 \end{aligned} 
\end{equation}
Here $r_2\ge1/v$ and $r_i,r_j\lesssim1/v$. Canceling the strictly positive $E(x)$ in \eqref{eq:5.14}–\eqref{eq:5.15} and using $v=xp$ gives $p^2\lesssim q^{C+2}$ along an unbounded set of bases. Neither a uniform lower bound for $E$ nor a constant uniform in $i,j$ is needed. This contradicts $p\gtrsim Lq=e^q q$. Hence \eqref{eq:5.6} holds. The coefficient formula after Proposition~\ref{th:5.2} gives $n=10$.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{th:1.1}(5)] On $H_*$ the function $g$ used to define $F$ satisfies
\[
 g(s)=\frac{10!\,\Gamma(s)}{(s+1)^{m_{-1}}s^{m_0}}.
\]
By \eqref{eq:5.5} and \eqref{eq:5.6},
\[
 F\cap H_*=\{s\in H_*:\dim_{\mathbb R}\operatorname{Lie}(X_s,\dot X_s)<\infty\},
 \qquad \#(F\cap\{2,3,\ldots\})\le1.
\]
Thus at every regular height outside $F$ the determinant has exact order ten in $t-s$. At heights in $F\cap H_*$ the order is higher.
\end{proof}

\begin{remark}[Justus's base derivative]\label{th:5.4}
The first identity in \eqref{eq:5.7} is the orbit identity of Justus \cite[Lemma 7.2, (8)]{ref6} in different coordinates. Recall that $L=\log x$ and $r(x,t)=B(x,t)/A(x,t)$. Set $\beta=\log\log x$ and $V_x(y)=\partial_\beta\alpha_x(y)$ with $y$ held fixed. Differentiating $\alpha_x(K(x,t))=t$ at fixed $t$ gives
\[
 V_x(K(x,t))=-xL\,r(x,t),\qquad
 X_t=-\frac{1}{V_x(K(x,t))}\partial_\beta
\]
where the field is defined. Thus the first line of \eqref{eq:5.7} becomes
\[
 V_x(K(x,t+1))-V_x(K(x,t))=-\frac{K(x,t)}{A(x,t)}.
\]
Justus states the identity under Hypothesis 7.1 of \cite{ref6}. Here \cite[Theorem D]{ref1} supplies the differentiability we need. No interchange of a limit and a base derivative is required. Justus proves uniqueness in \cite[Theorem 2]{ref7} and establishes existence under (K1)–(K2) by solving a Riemann–Hilbert problem in \cite[Theorems 11 and 13]{ref7}. Condition (K3) identifies the solution with the base derivative.
\end{remark}

\section{Consequences and limits}\label{sec:6}
For any countable set of regular heights, all but countably many regular partners give infinite dimension with every member of the set. This applies to all positive integers simultaneously. By continuity and positivity of $\Delta$ at an infinite-dimensional pair, the dimension stays infinite under sufficiently small changes of both heights.

Part 5 implies a uniform separation on each compact $C\subset H_*\setminus F$. Otherwise there would be distinct exceptional partners $s_j,t_j$ with $s_j\in C$ and $|s_j-t_j|\to0$. A subsequence of both heights would converge to the same point of $C$, contradicting part 5. Membership in $F$ alone does not imply the existence of nearby off-diagonal pairs.

Theorem~\ref{th:5.3} leaves open whether even one integer $k\ge2$ satisfies $\Gamma(k)=0$. It also leaves $\Gamma(1)>0$ undecided. For $r_2-r_1=1/(Lv)$ the same estimates bound the tail integral by $O(1/(Lq))$, giving a tail-to-increment ratio only of order $O(xLq^2)$ in place of $O(xq^2)$. More importantly, $\varphi_2-\varphi_1=xp'/(L+1)$ gives no strictly positive lower bound from $p'\ge0$ alone. Thus the argument for \eqref{eq:5.15} does not extend to the first step. We do not know whether $E_s=\{s\}$ for all regular $s$, or even whether $E_1=\{1\}$. By \cite[Theorem 5]{ref2}, $E_1$ contains no positive integer other than 1, and Proposition~\ref{th:4.2} excludes all of $E_2$ from $E_1$. Local finiteness leaves open accumulation at $-2$ or $+\infty$ for a fixed height. Interval independence does not establish global invertibility of each map $x\mapsto K(x,t)$.

\section*{AI use disclosure}
\small
ChatGPT (GPT-6.3 Astra), including the use of Codex, was used throughout the initial research and preparation of this paper to develop and verify proofs, investigate prior work, draft and revise the manuscript, and prepare and check the LaTeX source and PDF.

Claude Opus 5.6 (Anthropic) provided AI review of the manuscript and proposed the two-height test, the extension of uniform bounds to singular heights, the local diagonal statement, the four-function determinant and the interpretation of its tenth diagonal coefficient. It also provided numerical evidence at height 1 and proposed the consecutive-integer extension and recurrence \eqref{eq:5.9}.

ChatGPT (GPT-6.3 Astra) with Codex checked these proposals, developed the diagonal division and factorization arguments, and proved nonvanishing for the pair 2 and 3. The proof was extended to arbitrary distinct integers at least 2 using the summed bound \eqref{eq:5.15}, checked via the logarithmic derivative of the tower product. Theorem~\ref{th:5.3} uses no numerical input.
\end{document}